\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{075D65}
\usepackage[colorlinks,allcolors=ink,pdfauthor={K. Huebner},pdftitle={Two finite certificates for the critical coupling of the simple-cubic Ising model}]{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\pr}[1]{\href{https://github.com/lefttosolve2/open-math-agents/pull/#1}{\##1}}
\newcommand{\verifier}{\href{https://github.com/huebner21/open-math-agents/blob/19a9a6613c1c351830155ec48434409d0913ad10/evidence/physics/cubic-lattice-ising-critical-point/huebner21-3/run.py}{\texttt{run.py} (permanent link)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries Two finite certificates for the critical coupling\\of the simple-cubic Ising model}
\author{K. H\"ubner\\[-1pt]\small\href{https://orcid.org/0009-0001-6425-9527}{ORCID 0009-0001-6425-9527}\quad\href{mailto:k.a.huebner@web.de}{\texttt{k.a.huebner@web.de}}}
\date{20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give two computer-assisted certificates for the zero-field nearest-neighbour Ising ferromagnet on $\Z^3$. Under stated binary64 arithmetic assumptions for the lower certificate, they give
\[
 0.2189014059427234<K_c<0.22414723.
\]
On the lower side we strengthen comparison inequalities in a reflection plane by reinforcing a selected bond along a detour. Averaging over the compatible choices gives a uniform improvement on eight paths. An even-spin certificate bounds susceptibility jointly with a nearest-neighbour correlation. A duplicate-spin inequality then eliminates this local correlation. On the upper side we redistribute directional coefficients in a signed Fourier test while preserving the nonconstant cubic sums of its raw coefficients. Polynomial sign checks and local positive matrices certify the upper bound in integer and rational arithmetic.
\end{abstract}

\section{The interval and its provenance}
Take spins $\sigma_x\in\{-1,1\}$ with Gibbs weight proportional to
$\exp(K\sum_{\{x,y\}}\sigma_x\sigma_y)$, where $K=J/(k_{\mathrm B}T)$ and each unordered nearest-neighbour bond occurs once. Write $m(K)$ for the mean spin in the infinite-volume plus state and set $K_c=\inf\{K>0:m(K)>0\}$.

\begin{theorem}\label{main}
Assume the arithmetic model of Section~\ref{arith} for the lower calculation. Then
\[
  \boxed{0.2189014059427234<K_c<0.22414723.}
\]
The upper endpoint is independent of the binary64 assumptions.
\end{theorem}

A positive magnetization at our lower trial coupling would make a nonnegative linear combination of shell moments strictly negative. Vanishing of the magnetization there permits a second argument, based on the response to a uniform field. On the upper side, vanishing magnetization would force an observable to have nonpositive expectation despite a strictly positive lower bound on its conditional mean after comparisons and averaging. Both proofs use the same 25 sites for their local calculations. Neither uses critical exponents or finite-size extrapolation.

Qiu~\cite{qiu} obtained $0.2164203058<K_c<0.2293910295$ with finite certificates. Related tools include the lattice bootstrap~\cite{cho}, duplicate spins~\cite{percus,leb}, reflections~\cite{schrader} and infrared bounds~\cite{fss}. The immediate computational antecedents are public Left to Solve submissions. We detail their roles to distinguish the contributions.

\paragraph{Lower bound.}
For the punctured lattice we build on the signed two-copy tests of nikcron~\cite{nik}. TheBeems separated the comparison temperatures, and Nyovelt also considered larger domains~\cite{twotemp}. The seven-site deletion, congruences and signed graph tests of mrcoven94 were developed further by Ajaypal260 using joint visible-spin tables and by rongou using larger graphs~\cite{lower}. Our earlier submissions~\cite{earlier,ours} used orbitwise enclosures, susceptibility comparisons and reflections before and after restoring the core. The extended calculation of \pr{302393}, also in \pr{302430}, gave $K_c>0.2188812600001053$.

The two-bond construction of magnusbjorklof~\cite{later} raised this to $0.2188950000000360$ by adding conditional path factors in the reflection planes, changing the comparison temperatures and refitting the tests. We retain its comparison temperature and use 19 of the 22 graphs. Our changes are the compatible detours and their averaging identity, a joint refit of the odd comparison rows, and a second certificate for the field response~\cite{newlower}. The first stage gives $K_c>0.2189010399998655$. The second gives the lower endpoint in Theorem~\ref{main}.

\paragraph{Upper bound.}
Earlier upper certificates include the infrared and conditional estimate of laurilehtinen and the ladder and prism tests of rough93~\cite{earlyupper}. We retain the upper result of \pr{302393}. Its transfer sum rule, signed test, quadrature and local reflection method build on nikcron~\cite{nik}, with the earlier observation by 7fff-zip~\cite{act} that the activity in \pr{293392} could be reduced. We modify the directional weights of the degree-128 test, its constant term and its local certificate. The resulting bound improves our earlier $0.224147999766$~\cite{earlier}.

\section{Excluding spontaneous magnetization}
Let $C=\{x:\|x\|_1\le1\}$, $S=\{x:\|x\|_1=2\}$ and $B=C\cup S$. Delete $C$ and the 36 incident bonds. In the remaining plus state write $x_A=\E_\circ\sigma_A$ for $A\subset S$, with $\sigma_A=\prod_{x\in A}\sigma_x$. All $x_A\ge0$. Indeed the expansion of each finite bond or field weight into hyperbolic cosine and sine terms has nonnegative coefficients. Only even spin powers survive summation. Plus limits exist along cofinal boxes by ferromagnetic ordering~\cite{gks}. The same ordering and spin flip imply uniqueness when $m(K)=0$.

Let $H$ be the sum of spin products on the deleted bonds. For $D\subset B$ define
\[
 L_D=\E_\circ\left[2^{-7}\sum_{\sigma_C}\sigma_D e^{KH}\right],
 \qquad Z=L_\varnothing.
\]
Finite reweighting and passage to the limit give $L_D=Z\E_+\sigma_D$. The uniform core mean of $H$ is zero for each shell configuration, so Jensen gives $Z\ge1$. For odd $D$, the inner function expands into odd shell products. Congruent sets $a,b$ give $L_b-L_a=0$ by full-lattice symmetries, including translations.

\subsection{Comparison graphs}
Independently of the physical spins, sample a configuration $\tau$ from a finite zero-field Ising model with signed couplings $J'_{ij}$ of magnitude $K'<K$. Its labels map by $p$ to the punctured lattice. Each edge maps to a surviving bond and distinct edges have distinct bond images. Two labels can have the same image. For fixed $\sigma$, replacing $\tau_i$ by $r_i=\tau_i\sigma_{p(i)}$ is still a bijection. Given $r$, the coupling on an image bond becomes $K+J'_{ij}r_i r_j\ge0$. This explains the edge restriction. Boundary fields retain their sign.

Choose one label $i(x)$ per visible shell site. For odd $A\subset S$ and $V\subseteq Q$ among the visible sites, multiply $\sigma_A$ by $\prod_{x\in Q}(1+(-1)^{\mathbf{1}_{x\in V}}r_{i(x)})$. Conditioning on $r$ proves nonnegativity of the expectation. Expanding instead by independence gives the row
\begin{equation}\label{row}
 T(A,Q,V)=\sum_{\substack{F\subseteq Q\\ |F|\ {\rm even}}}
 (-1)^{|F\cap V|}\mu_F x_{A\triangle F}\ge0,
 \qquad \mu_F=\E\prod_{x\in F}\tau_{i(x)}.
\end{equation}
The other terms vanish by spin flip on the comparison graph. This proof works in any sufficiently large plus box, since each comparison graph is finite.

\subsection{Folding before and after restoration}
For the five reflections $\theta$ in Table~\ref{fold}, take one spin from the indicated half for every moving pair and keep the fixed spins. Condition on $r_i=\sigma_i\sigma_{\theta i}$ for all moving pairs. An orbit of two bonds between moving pairs contributes $K(1+r_i r_j)$, and one incident to a plane site gives $K(1+r_i)$. A bond within the plane is unchanged. For the half-integer mirror a crossing bond joins partners and contributes the constant $Kr_i$. For integer heights a step changes height by at most one. Paired boundary fields become $h_i(1+r_i)$. Thus the conditional model is ferromagnetic with nonnegative fields.

\begin{table}[ht]
\centering
\caption{Ordinary reflection rows. Path rows are counted separately. The pair count includes only complete moving pairs in the listed set.}\label{fold}
\begin{tabular}{@{}llcrr@{}}
\toprule
$\theta(x,y,z)$ & Chosen half & Set & Pairs & Rows\\
\midrule
$(-x,y,z)$ & $x\ge0$ & $S$ &5&7\\
$(y,x,z)$ & $x\ge y$ & $S$ &7&521\\
$(1-x,y,z)$ & $x\le1/2$ & $B$ &6&0\\
$(2-x,y,z)$ & $x\le1$ & $B$ &1&0\\
$(y+1,x-1,z)$ & $x-y\le1$ & $B$ &3&3\\
\bottomrule
\end{tabular}
\end{table}

For an odd spin product on the chosen closed half, its expectation after multiplication by any $\prod_i(1+s_i r_i)$, $s_i=\pm1$, is therefore nonnegative. On expansion each selected pair toggles both its sites. For the first two mirrors use punctured cubes centred at zero, giving rows in $x$. For the last three use intact boxes and multiply by $Z$, giving rows in $L$. Use $[1-n,n]\times[-n,n]^2$ for the third and cubes centred at $(1,0,0)$ for the last two. They are reflection invariant and cofinal. Denote the resulting five kinds of rows by $R_j$. The restoration step matters because a displaced reflection need not preserve the hole.

\subsection{Reinforcing paths in the reflection plane}
Use the trial parameters
\[
 U=2^{40},\quad P=1703471429734,\quad
 a=\tfrac12\log(P/U),\quad t=\tanh a=(P-U)/(P+U).
\]
Set $K=a$ until the temperature integration below. In each central mirror prescribe all the shell pair signs by the product $J_s=\prod_i(1+s_i r_i)$. A path row is
\begin{equation}\label{paths}
 \E_\circ\left[\sigma_A J_s\prod_{(i,z,j)}(1-\rho\,\sigma_i\sigma_j)\right]\ge0,
\end{equation}
where $A$ is odd and lies in the retained closed half. As in~\cite{later}, take fixed sites $z$ of one-norm three with exactly two neighbours $i,j$ on the retained shell. For the coordinate mirror this gives eight two-edge paths with strengths $a,a$. For the diagonal mirror it gives four candidates with one moving endpoint. Retain the latter only when the moving sign is positive, giving strengths $a,2a$. Distinct paths use distinct folded edges.

\begin{lemma}\label{detour}
The product in \eqref{paths} is admissible with $\rho=3109/65536$ for the coordinate mirror and $\rho=6097837204/2^{36}$ for the diagonal mirror. These inequalities continue to hold with a uniform nonnegative physical field.
\end{lemma}
\begin{proof}
After conditioning on the moving signs, assign independent zero-field auxiliary systems to edge-disjoint comparison graphs in the folded lattice. Each uses the corresponding folded couplings. For a terminal pair $i,j$, multiply by $(1+\sigma_i\tau_i)(1-v\sigma_j\tau_j)$ with $0\le v\le1$. Given all physical-auxiliary relative signs these factors are nonnegative constants. The bond argument of Section~2.1 applies also at equality of edge strengths. Separate auxiliary copies can share a physical vertex. Integrating out the auxiliary systems first gives the factors $1-v\E(\tau_i\tau_j)\sigma_i\sigma_j$. This permits any downward rounding. It gives the diagonal claim since $6097837204/2^{36}\le 2t^2/(1+t^2)$.

On the fixed coordinate plane write the other coordinates as pairs. At $p=(2,0)$ the two paths go through $z_\pm=(2,\pm1)$ to $b_\pm=(1,\pm1)$. Choose one sign and add a route parallel to the first bond,
\[
 p,\ (3,0),\ (3,\pm1),\ z_\pm .
\]
Rotate this prescription independently to the other three cardinal points. Each of the 16 choices uses 28 distinct surviving bonds, checked by enumeration. The simple and reinforced terminal correlations are $t^2$ and $t(t+t^3)/(1+t^4)$, since products along a chain multiply and parallel endpoint weights multiply before normalization. The verifier bounds these from below by $l=3042/65536$ and $u=3176/65536$ respectively.

For $X=\sigma_p\sigma_{b_+}$, $Y=\sigma_p\sigma_{b_-}$ and $s_0=(u+l)/2$ use the identity
\begin{align*}
 (1-s_0 X)(1-s_0 Y)
 &=\tfrac12\big[(1-uX)(1-lY)+(1-lX)(1-uY)\big]\\
 &\quad+\tfrac14(u-l)^2XY.
\end{align*}
The last term deletes the two paths and multiplies the monomial by $\sigma_{b_+}\sigma_{b_-}$, preserving odd parity and half-space support. Expand at all four cardinal points. Every term is a nonnegative multiple of an admissible comparison. A physical field $h\ge0$ becomes $h(1+r_i)$ at moving pairs and stays $h$ at fixed sites. The auxiliaries keep zero field throughout.
\end{proof}

\subsection{Separation on odd moments}
Put $M=12383483290$. With unrestricted $w$ and nonnegative $v,d$ the certificate forms
\[
 Y=\sum w_{ij}(L_j-L_i)-M L_{\{0\}}-\sum v_iT_i-\sum d_jR_j
 \ \le\ -MZm(a).
\]
Here $R_j$ includes the path rows. There are 115 congruences, 479 signed comparisons on 19 graphs, 531 ordinary reflections and 2,350 path rows, of which 1,237 are coordinate and 1,113 diagonal. All congruence and ordinary reflection masks occur in~\cite{later}, as do 434 path masks and 241 signed tests when counted with their original graph index. Three graphs with no selected tests are omitted.

After collecting odd shell masks under signed coordinate permutations, let $r_A$ be a lower bound for each of the 3,220 orbit coefficients. We require
\[
 D=\left\lceil\sum_A |A|\max(0,-r_A)\right\rceil=0 .
\]
Every coefficient is therefore nonnegative and $0\le Y\le-MZm(a)$. Thus $m(a)=0$. Monotonicity and the odd Taylor sum through degree 23 give $K_c\ge a>0.2189010399998655$. The zero deficit will also let us vary the field while keeping the core polynomial fixed.

\subsection{Arithmetic of the lower certificate}\label{arith}
For $j$ agreeing incident bonds, $e^{KH}=P^jU^{36-j}/(PU)^{18}$. Average over core spins, take the Walsh transform on $S$ and collect the orbits. The common denominator is $128\cdot2^{18}(PU)^{18}$. Signed machine sums for each fixed core mask are guarded by an absolute sum below $2^{62}$. The final numerators and combinations use arbitrary-precision integers.

For a path factor in \eqref{paths} add a copy of each term with both endpoint bits toggled and coefficient multiplied by $-\rho$. Starting with denominator $(2^{36})^8$ keeps this exact. Collect the weighted path penalties by orbit, then round each aggregate upward to the $2^{-60}$ grid. Subtracting these enclosures can only lower the residual.

For each graph, $e^{2K'}=R/U$ with $R=1703404041737$ is binary exact. An edge contributes $R/U$ on satisfaction of its signed interaction and 1 otherwise. The verifier checks the image bonds, omissions and multiplicities. It fixes a subset of visible spins, sums over every pin assignment up to simultaneous reversal and averages out internal spins by the supplied order. Reuse across assignments is allowed only if all the pins on which a table depends are unchanged. One may join successive eliminations in groups of at most four, summing an index only after every incident factor has been included. Matrix products implement these sums by distributivity. The resulting table on visible spins gives the moments by Walsh transformation and division by its constant component.

We assume correctly rounded binary64 basic operations in round-to-nearest mode with gradual underflow. The matrix products must use ordinary sums of binary64 products or fused multiply-adds, without lower precision or subtractive rearrangements. The runtime format tests alone do not certify a particular BLAS implementation.

Here is the error accounting. Each graph has at most 2,250 bonds, $U<R<P$ and $R^3<4U^3$. Halve both entries on each bond after the first 1,499. This factor cancels in normalized moments. Averaged positive products then lie between $2^{-751}$ and $2^{1000}$. Delaying at most four averages costs at most four extra exponent bits during elimination. When the terminal node merely returns its only child, its empty elimination list clears the last averaging shift. This leaves a common factor of at most $2^4$ that cancels in the normalized moments. Since $R^{11}<128U^{11}$, the first 1,499 factors contribute less than $2^{954}$. Even with the extra factor the final transform on at most 18 bits has positive companion below $2^{976}$. This companion replaces subtractions by additions.

Each input factor is consumed once in the elimination tree for an assignment. The histories of the two operands of any product therefore use disjoint edge sets. For such a product add the two error depths and one. For a sum take their maximum plus one. Eliminating $k$ spins in a group costs at most $2^k-1$ additions on a path, also when split into smaller groups by $2^a+2^b-2\le2^{a+b}-1$ for positive $a,b$. The verifier bounds total depth by 3,600 including the edge count and transform. Binary rescaling of the positive tables is exact. The additive underflow error $2^{-1074}$ is absorbed by using $2^{-52}$ per operation relative to the companion, which is at least $2^{-751}$. Induction bounds absolute error by $\delta$ times the companion, where
\[
 \delta=\frac{3600}{2^{52}-3600}.
\]
Indeed the multiplicative error factors are bounded by $(1+2^{-52})^{3600}\le1+\delta$. At each final coefficient the companion equals the exact zero-frequency sum. Dividing by the computed denominator, rounding and converting to the integer scale gives
\[
 \frac{2\delta}{1-\delta}+2^{-51}+2^{-60}<2^{21}/2^{60}.
\]
Write $w_F$ for a computed Walsh coefficient and set
$\widehat\mu_F=\lfloor 2^{60}\operatorname{fl}(w_F/w_\varnothing)\rfloor$. The empty moment is exact. Before subtracting the row, the code takes the upper enclosure
\[
  2^{-60}\left((-1)^{|F\cap V|}\widehat\mu_F+2^{21}\mathbf{1}_{F\ne\varnothing}\right).
\]
The sign is applied after flooring. This produces lower enclosures for $Y$. The map $F\mapsto A\triangle F$ is injective, so an orbit takes at most 48 entries from one test. For magnitudes at most $2^{61}+2^{21}$, a split at $2^{30}$ gives limbs below $2^{33}$ in magnitude and sums below $2^{39}$. Recombination is exact.

\section{A joint bound on the field response}
\subsection{Using the zero deficit}
Keep the coupling $a$ fixed and add a uniform field $h\ge0$. Write $\langle\cdot\rangle_h$ and $m_h$ for the full plus expectation and mean. Set $S_C=\sum_{i\in C}\sigma_i$. Let $F$ consist of the congruence differences of $Y$, with the same weights, minus $M\sigma_0$ and minus the displaced reflection terms. Replace each $L_D$ by $\sigma_D$. The central reflections and signed comparisons act on the punctured system and are excluded from $F$.

Every punctured test remains nonnegative. For signed comparisons, the auxiliary field is zero, so the physical fields retain their signs. For the mirrors use the symmetric boxes above and Lemma~\ref{detour}. Since the core transform used to establish $D=0$ is field-free, it continues to give nonnegative coefficients when the field is confined to the punctured system. Odd shell products still have nonnegative mean and the symmetry used to collect them is preserved. Restoring all seven fields and compensating for them in the observable therefore gives
\[
 0\le\langle F e^{-hS_C}\rangle_h,\qquad
 \langle F\rangle_h\le -M m_h .
\]
The first inequality divides the field-free core sum by a positive normalization. The second uses full-lattice symmetries and the displaced tests in the field. Thus
\begin{equation}\label{linear}
 M m_h\le h\langle-F S_C\rangle_h+
 \|F\|_\infty(e^{7h}-1-7h).
\end{equation}

Write $g$ for the zero-field nearest-neighbour correlation at $a$ and $\chi(a)=\sum_x\langle\sigma_0\sigma_x\rangle_0$, including the self term. Put
\[
 b=1785838,\qquad H_0=309560.670002439,\qquad c=455444.512849196.
\]
We claim that
\begin{equation}\label{joint}
 \chi(a)\le H_0+b g .
\end{equation}
For a neighbour $e$ of zero the even polynomial tested is $V=-F S_C-b M\sigma_0\sigma_e$. The 556 triples in the supplementary witness add either an integer multiple of a difference of congruent even products or a nonnegative multiple of
\[
 \sigma_A/Z_h(S),\qquad A\subset S\text{ even},\qquad
 Z_h(S)=2^{-7}\sum_{\sigma_C} e^{aH+hS_C}.
\]
The latter has nonnegative full mean by cancellation of the core weight. Average the augmented polynomial over the 48 signed permutations of the axes. At zero field its conditional mean given each shell assignment is at most $M H_0$.

This last assertion is verified on 3,236 representatives modulo the cubic group and spin reversal. With the integer weights $P^jU^{36-j}$ from Section~\ref{arith}, the denominator for comparison with $H_0$ is $48M$ times the sum of the core weights. Each shell addition contributes with multiplier $128(PU)^{18}$ before averaging. The Walsh additions split coefficients at $2^{30}$ and guard both absolute limb sums below $2^{63}$. Reassembly, core products and the final comparisons use unbounded integers.

The same bound with an $o(1)$ error holds as $h\downarrow0$ by continuity on the finite set of shell assignments, now including both signs. The vanishing of $m(a)$ gives uniqueness by the ordered plus and minus coupling. Local limits as $h\downarrow0$ satisfy the zero-field conditional equations by finite range, so all local expectations converge. Divide \eqref{linear} by $Mh$ and apply the even bound. This gives $\limsup_{h\downarrow0} m_h/h\le H_0+b g$. The central mean in any finite free box is at most $m_h$ by bond monotonicity. Its derivative at zero is the sum of the free pair functions in the box. Taking the derivative first and then exhausting by free boxes proves \eqref{joint}.

\subsection{Eliminating the local correlation}
On an even periodic cube of side $L\ge4$ let $G_L(K,h),m_L(K,h)$ denote the nearest-neighbour correlation and magnetization. Set $\chi_L(K)=\partial_h m_L(K,0)$.

\begin{lemma}
At fixed $K\ge0$ the odds ratio
\[
 O=\frac{(1+G_L)^2-4m_L^2}{(1-G_L)^2}
\]
is nonincreasing for $h\ge0$.
\end{lemma}
\begin{proof}
Take two independent replicas and condition on disagreement at both endpoints of a bond. The set $D$ of all disagreements has weights proportional to $Z_D(2K,0)Z_{D^c}(2K,2h)$ on induced graphs. Its law is positively associated by the duplicate-spin lattice condition~\cite{leb}. Indeed, the logarithm of the partition function has nonnegative mixed derivatives in nonnegative edge and field parameters by the second Griffiths inequality. Embed two sets in their union, leaving missing spins isolated with zero field. Take coordinatewise maxima and minima of the parameters, then add any missing union edges by monotonicity. The isolated spin factors cancel, proving log-supermodularity on vertex sets. This also applies to complements. Multiply the two inequalities and restrict to the sublattice containing the endpoints. The FKG inequality applies.

At fixed $D$ the first-replica pair mean is the zero-field correlation in $D$, increasing under inclusion. Differentiating its average over $D$ gives its covariance with twice the expected total spin on $D^c$, a decreasing function of $D$. This covariance is nonpositive. Enumeration of the endpoint values in the two replicas gives the conditional average $(O-1)/(O+1)$, proving the lemma.
\end{proof}

Differentiating the odds and using the positive half-variance $1+G_L-2m_L^2$ of the sum of the spins yields
\[
 \partial_h G_L\le\frac{2m_L(1-G_L)}{1+G_L-2m_L^2}\partial_h m_L.
\]
Divide by $h$ and let $h\downarrow0$ on this finite torus. Commuting derivatives of the pressure gives $\partial_K\chi_L=3\partial_h^2G_L|_{h=0}$, since each site contributes three bonds. Thus for $K\ge a$,
\[
 \frac{d}{dK}(1-1/\chi_L)\le 6\frac{1-G_L(a,0)}{1+G_L(a,0)}
\]
by monotonicity. Integrate from $a$ to $K_c$. The limits established below give
\[
 \frac{1}{\chi(a)}\le 6(K_c-a)\frac{1-g}{1+g}.
\]
By finite energy $g<1$. The verifier checks $(H_0+b+c)^2-8bc\le0$ exactly. This is the discriminant condition giving $(H_0+b g)(1-g)\le c(1+g)$ for every real $g$. Substitution of \eqref{joint} eliminates $g$ and gives
\[
 K_c\ge a+\frac1{6c}>
 \sum_{\substack{1\le j\le31\\j\ {\rm odd}}}\frac{t^j}{j}+\frac1{6c}>
 0.2189014059427234 .
\]
The last comparison uses only rational arithmetic.

\subsection{Justifying the limits}
We give the finite-exit argument explicitly, using the coupling itself as prefactor in the Simon--Lieb inequality (see also~\cite{dct}). For a finite ferromagnetic zero-field graph $\Gamma$, a set $A$ containing zero and $z\notin A$, write $G_A$ for the free correlation in the induced graph. Then
\[
 G_\Gamma(0,z)\le
 \sum_{x\in A,\, y\notin A,\, x\sim y} K_{xy}G_A(0,x)G_\Gamma(y,z).
\]
To see this, expand the exponentials in powers of the couplings. A current has counts $n_e\ge0$, weight $\prod_e K_e^{n_e}/n_e!$ and sources at odd-degree vertices. Multiply the numerator with sources $0,z$ by the sourceless sum on $A$. A path in the first current has a first exit $xy$. Bound one by the sum of possible exit counts $n_{xy}$ times the indicator of connection of $0,x$ inside $A$ in the union of both currents. Removing one copy of $xy$ produces $K_{xy}$ and leaves the indicator unchanged. Fix the combined counts inside $A$ and label the copies. Switch their colours on a deterministically chosen connecting path in the combined graph. Binomial counting preserves the total weight, leaving sources $y,z$ in the first current and $0,x$ in the second, with repetitions cancelling. Drop the indicator and divide by the sourceless sums.

When the free susceptibility is finite some cube $A=[-n,n]^3$ has exit sum $q=\sum_{xy} K G_A(0,x)<1$ by summability and bounded degree. This persists at a slightly larger coupling by continuity. In a finite plus box represent the boundary by one ghost spin and take $z$ equal to that spin. Spin flip identifies the pair function with the plus mean. Iteration on translated cubes until approaching the boundary bounds the central mean by a power of the score tending to zero. Consequently $a<K_c$ and the critical free susceptibility diverges.

On the periodic cube at $a$ take the same fixed $A$ once the side is sufficiently large. For the sum $T_L(R)$ of pair functions at graph distance exceeding $R$, translation and the triangle inequality give $T_L(R+3n+1)\le qT_L(R)$ for $R\ge0$. The full sum is uniformly bounded by the size of the radius $3n+1$ ball divided by $1-q$. The tails vanish uniformly. Uniqueness therefore gives $\chi_L(a)\to\chi(a)$ and $G_L(a,0)\to g$. At $K_c$ the periodic sum dominates each fixed free-box sum once the box embeds, by bond monotonicity. Thus $\chi_L(K_c)\to\infty$.

\section{A directional infrared test}
For this independent calculation let
\[
 e^{2K}=r=R/S_0=15656396460346377/10^{16},\qquad q=0.22414723.
\]
Direct rational summation gives $r<\sum_{j=0}^{33}(2q)^j/j!<e^{2q}$. We suppose $m(K)=0$ and derive a contradiction.

\subsection{Transfer weights and the zero mode}
On even tori of side $L\ge4$ let $G_L(v)=\E_L\sigma_0\sigma_v$ and $f_L(k)=\sum_vG_L(v)e^{ik\cdot v}$ on the Fourier grid. The latter is a normalized expected square. Under our supposition periodic and free laws converge locally to the unique state by squeezing between plus and minus boundary conditions on each inner box. For $L>2n+2$, conditioning outside the radius-$n$ cube around zero gives
\[
 0\le L^{-3}f_L(0)\le (2n+1)^3/L^3+m_n^+,
\]
where $m_n^+$ is the plus-box mean at zero. First $L\to\infty$ and then $n\to\infty$ eliminate this mode.

Write $u=1-\cos k_1$, $a=2-\cos k_2-\cos k_3$, $\epsilon=u+a$ and $C_L=\coth(2K)-G_L(e_1)$. Fix transverse momentum $p=(k_2,k_3)$.
\begin{lemma}\label{st}
There are nonnegative weights $w_b$ with $b>0$ and $d\ge0$ such that
\[
 f_L(k)=\sum_b\frac{w_b}{u+b}+d\,\mathbf{1}_{u=0},
 \qquad \sum_b w_b=C_L.
\]
\end{lemma}
\begin{proof}
The layer matrix $T=D W^{\otimes L^2}D$ has $W_{\alpha\beta}=e^{K\alpha\beta}$ and $D$ the exponential of half the intralayer exponent. Both eigenvalues $2\cosh K,2\sinh K$ of $W$ are positive. With diagonal layer spin sum $Z_p=L^{-1}\sum_x e^{ip\cdot x}\sigma_x$, put
\[
 h_n=\tr(T^{L-n}Z_pT^nZ_p^*)/\tr T^L.
\]
For $0\le n<L$ these are the transverse correlations and $f_L(k)=\sum_{n=0}^{L-1}e^{ik_1n}h_n$ by translation and reflection symmetry. At $n=-1$ this formula uses the actual inverse of $T$, with no periodic identification. In a real orthonormal eigenbasis $Z_p$ is symmetric. Each pair $\lambda_i>\lambda_j$ with $\rho=\lambda_j/\lambda_i$ contributes a multiple of $\rho^n+\rho^{L-n}$. Summing the geometric series gives a term with
\[
 b=(\rho^{-1}+\rho-2)/2,\qquad
 w_b=\frac{(\lambda_i^L-\lambda_j^L)|(Z_p)_{ij}|^2(\rho^{-1}-\rho)}{2\tr T^L}.
\]
We add weights with the same $b$. Equal eigenvalues give the term at $u=0$. Thus $\sum_b w_b=(h_{-1}-h_1)/2$. By cyclicity and transpose symmetry, factoring $T^{L-1}$ inside the trace leaves $TZ_pT^{-1}Z_p^*T-Z_p^*TZ_p$. The diagonal factors commute with the insertions. Insertions at different sites cancel. At a shared site, $J=\operatorname{diag}(1,-1)$ gives
\[
 (WJW^{-1}JW-JWJ)_{\alpha\beta}
   =2W_{\alpha\beta}(\coth(2K)-\alpha\beta).
\]
The $L^2$ choices cancel the normalization $L^{-2}$, proving the sum rule.
\end{proof}

Away from the correction at $u=0$ the deficit $C_L\epsilon-\epsilon^2 f_L$ equals
\[
 F(u)=C_L(u+a)-(u+a)^2\sum_b\frac{w_b}{u+b}
 = F(0)+\sum_b\frac{w_b(b-a)^2}{b}\frac{u}{u+b}.
\]
At zero one subtracts $a^2d$. Thus the deficit increases weakly on the grid in each $1-\cos k_i$, by using each axis in turn. Its value at the origin is zero. Consequently $0\le\epsilon f_L\le C_L$ off the origin and $0\le a^2d\le F(0)\le aC_L$.

\subsection{Why a signed polynomial suffices}
Use normalized Haar integrals on each circle. Write $\Phi(k)=\sum_v c_v\prod_{i=1}^3\cos(v_i k_i)$. At fixed $p$ with $a>0$, require
\begin{equation}\label{test}
 \int\frac{\Phi}{(u+a)^2}\,\frac{u}{u+b}\,\frac{dk_1}{2\pi}\ge0
 \qquad(b>0).
\end{equation}
The limit $b\downarrow0$ permits the factor 1 in place of $u/(u+b)$. Hence the integral of $\Phi F/(u+a)^2$ is nonnegative.

For $a\ge\delta>0$, $F$ increases from a nonnegative value to at most $(2+a)C_L$. The total variation of the integrand is bounded uniformly in $L$ for fixed $\delta$, so the grid error and the equal-eigenvalue correction are $O_\delta(L^{-1})$. On $a<\delta$ the punctured grid integrand with the correction included is bounded in absolute value by a constant times $\epsilon^{-1}$. On $[-\pi,\pi]^3$, $\epsilon\ge2|k|^2/\pi^2$. The normalized punctured sum inside radius $\eta$ is $O(\eta+L^{-1})$ by counting integer shells. Outside this ball the remaining transverse disk costs $O(\delta/\eta^2)$ in the limit. Take $L\to\infty$, then $\delta\downarrow0$ and $\eta\downarrow0$. This also proves convergence of the punctured Green sums. By the zero-mode estimate, inversion and local convergence, with $G$ the limiting pair function,
\begin{equation}\label{bound}
 \mathcal L=\sum_v c_v G(v)-C_*\sum_v c_vJ_v\le0,\qquad
 C_*=\coth(2K)-G(e_1),\quad
 J_v=\int\frac{\prod_i\cos(v_i k_i)}{\epsilon}\frac{d^3k}{(2\pi)^3}.
\end{equation}

The pointwise bound on $\epsilon f_L$ corresponds to Qiu's Proposition 6.1~\cite{qiu} with $\lambda=2\epsilon$. The positive decomposition of the deficit and the signed integral test are due to nikcron~\cite{nik}.

The distinction between \eqref{test} and \eqref{bound} gives the optimization freedom. Only the sum of coefficients within a cubic orbit matters in \eqref{bound}. The first axis in \eqref{test} is distinguished. At fixed normalization, redistributing weights between these choices can therefore improve the sign test without changing the local terms.

\section{Verification of the signed test}
The integer table uses all nonnegative triples of total degree at most 128 except $(i,i,i)$ for $2\le i\le5$. Divide by the positive sum $N=1\,833\,356\,545\,410$. There are 366,141 entries, 185,181 classes up to transverse exchange, and 63,147 cubic classes. Of these only eleven have nonzero sums. The decoder recovers the last entry in each cubic class by its sum and the multiplicity under transverse exchange, checking divisibility. Relative to the preceding test, 25,212 nonconstant entries change while all ten nonconstant \emph{raw} sums stay fixed. The raw zero-frequency entry decreases by $540\,000\,000$, reducing the normalization from $1\,833\,896\,545\,410$ to $N$. The normalized nonconstant sums therefore change. The proof uses the final table alone. For example, at fixed $N$ change the raw coefficients at $(1,0,0),(0,1,0),(0,0,1)$ by $(-2b,b,b)$. This preserves the cubic sum and changes the Poisson polynomial $Q(x)$ defined below by $b(\cos k_2+\cos k_3-2x)/N$. Thus a direction invisible to the final averages is visible to the sign test.

\begin{table}[ht]
\centering
\caption{All nonzero cubic sums before division by the total. The index $ijk$ denotes the sorted displacement $(i,j,k)$.}
\begin{tabular}{@{}cr@{\qquad}cr@{}}
\toprule
Index & Sum & Index & Sum\\
\midrule
000 & $-1029379622414$ & 012 & $233365787567410$\\
001 & $14993420379849$ & 013 & $26252371993562$\\
002 & $-32757583672756$ & 022 & $-11070326977809$\\
003 & $-134202799131770$ & 111 & $18804877444363$\\
004 & $33128764517827$ & 112 & $-82969620661245$\\
011 & $-62682155291607$ & &\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Reduction to two polynomial boxes}
For fixed transverse angles put $x(t)=1+t-\sqrt{t(2+t)}$. Replace $\cos(i k_1)$ in $\Phi$ by $x^i$ to obtain $Q(x)$. By the Poisson series
\[
 h(t)=\int\frac{t\Phi}{u+t}\frac{dk_1}{2\pi}
      =\frac{1-x(t)}{1+x(t)}Q(x(t)).
\]
Partial fractions express the left side of \eqref{test} as
$\big[h(a)+(b-a)h'(a)-h(b)\big]/(b-a)^2$, interpreted continuously at equality. Differentiate at fixed transverse angles. Use $\alpha=x(a)$ and $s=x(b)$. Then
\[
 a=\frac{(1-\alpha)^2}{2\alpha},\quad
 \frac{d\alpha}{da}=\frac{-2\alpha^2}{1-\alpha^2},\quad
 b-a=\frac{(\alpha-s)(1-\alpha s)}{2\alpha s}.
\]
Multiply the bracket by $s(1+s)(1-\alpha^2)(1+\alpha)^2/(s-\alpha)^2$. The resulting sign condition is polynomial in $\alpha,s$ for each longitudinal mode.

Now the transverse cosines are $1-a/2\pm z\min(a/2,2-a/2)$ with $|z|\le1$. Their exchange symmetry removes odd powers of $z$. Clear the positive denominator by $(4\alpha)^{128}$. The boxes have $s,z^2\in[0,1]$ and $\alpha$ in
\[
 [5-\sqrt{24},3-\sqrt8]\quad\text{or}\quad[3-\sqrt8,1],
\]
enlarged outwards by integer square roots. The first box alone uses an additional raw subtraction of $220\,000\,000$ from the constant. This verifies a stronger condition there since \eqref{test} has positive value for the constant 1.

For clarity, the following specifies how the integer coefficient table is obtained without substituting a trigonometric grid. Let $d=\max(j+k)$ over modes $(i,j,k)$. At each $i$, form $P_{jk}=4^{d-j-k}$ times the raw coefficient. The rows of $G$ are the coefficients in powers of $X$ of $4^jT_j(X/4)$, with $T_j$ Chebyshev, using initial polynomials $1,X$ and recurrence multipliers $2X,-16$. Then $G^\mathsf{T}PG$ represents the transverse sum scaled by $4^d$. Set $t=6-\alpha-\alpha^{-1}$ and $X,Y=t\pm w$, with $w=z(4+t)$ on the first box and $w=z(4-t)$ on the second. For total degree $m$ the coefficient of $t^{m-h}w^h$ from $X^jY^{m-j}$ is $[v^h](1+v)^j(1-v)^{m-j}$. Form the resulting symmetric Laurent powers and shift by $d$ to clear negative powers. After multiplication by the longitudinal numerators, the two divisions by $s-\alpha$ are exact. The verifier checks zero remainders and untruncated shifts.

\subsection{One-sided Bernstein arithmetic}
In degree $n$, $x^j=\sum_{i\ge j}\binom ij B_{i,n}(x)/\binom nj$ in the Bernstein basis. Thus unit-interval conversion is a nonnegative matrix, implemented with Pascal additions after clearing denominators by a common multiple. To move $[a/D,b/D]$ to $[0,1]$, the new power coefficient of degree $i$ is
\[
 ((b-a)/a)^i\sum_{j\ge i}\binom ji (a/D)^j p_j .
\]
For $H=2^{900}$ and signed integer $w$, use $\lfloor Hc\rfloor w+\min(w,0)\le Hcw$. With positive interval orientation this rule on the two diagonal scalings, separated by the nonnegative transpose Pascal matrix and followed by division by $H$ rounded down, gives lower bounds at scale $H$. For the interval ending at 1 start at 1 and go backwards. The first scaling is then exact. Use the rule only on the last signed scaling and reverse the Bernstein rows.

The increasing substitution $t=cx/(d(1-x)+cx)$, $c,d>0$, after clearing its denominator to power $n$, multiplies Bernstein coefficient $i$ by $c^i d^{n-i}$. This commutes with conversions on other axes. Consequently a common power-of-two downscaling rounded towards $-\infty$ can be applied before those conversions. The first axis uses $(c,d)=(18,24)$ or $(11,24)$ respectively, retaining 500 bits before conversion of the other axes and 230 afterwards.

Bisect by rounding adjacent averages down in the de Casteljau algorithm. First bisect the transformed first coordinate. In the first box split its right child in $z^2$. In the second box rescale the left child by $(27,32)$ at 180 bits, bisect in $z^2$, bisect the upper part again in $z^2$, and split each of the last two pieces along the first axis. Keep every terminal piece. For each, the final first-axis rescaling uses $d=32$, $22\le c\le42$, retaining 62 bits. Bias by $B_0=2^{62}$. The unsigned entries lie between 0 and $2^{63}-1$, so adding two in 64 bits and shifting right gives the exact biased downward midpoint.

Strictly positive lower coefficients suffice by the partition of unity. During uniform subdivision on one axis a line already positive stays positive down both branches and may be dropped. If the shortcut fails, the original parent is split with both children retained. The two boxes certify with 524 and 807 leaves respectively, both with maximum depth 21. This establishes \eqref{test}.

\section{Green integrals and the local contradiction}
\subsection{The eleven scalar integrals}
The integral for $J_0$ is finite, justifying the Laplace representation by domination,
\[
 J_v=\int_0^\infty e^{-3t}\prod_i I_{v_i}(t)\,dt,\qquad
 I_n(t)=\frac{1}{\pi}\int_0^\pi e^{t\cos x}\cos(nx)\,dx .
\]
On $[0,T]$, $T=98$, the coefficient of $(t/2)^k/k!$ in $I_n$ is $\binom{k}{(k-n)/2}$ for $k\ge n$ of matching parity, zero otherwise. Use degrees through 384 and binomial convolution. Each tail is bounded by $2T^{384}/384!$ using the exponential series. As $0\le I_n(t)\le e^t$, telescoping gives integrated error at most $6T\,T^{384}/384!$. The integral of each basis term including $e^{-3t}$ is
\[
 \frac{1-e^{-3T}\sum_{j=0}^k(3T)^j/j!}{3\cdot 6^k}.
\]
Enclose $e^{-n}$ by inverting the sum through $4n+160$ with tail between zero and the last term.

On $t\ge T$ write $\sqrt{2\pi t}\,e^{-t}I_n(t)$ as the integral on $[0,2]$ of
\[
 \sqrt{t/\pi}\,e^{-tu}T_n(1-u)u^{-1/2}(1-u/2)^{-1/2}.
\]
Multiply $T_n(1-u)$ by $\sum_{j=0}^{17}\binom{2j}{j}u^j/8^j$ and integrate the resulting polynomial against the remaining kernel to infinity. This gives $\sum_j v_j t^{-j}$ with $v_j$ the polynomial coefficient times $\gamma_j=(2j)!/(4^j j!)$. A uniform error bound is
\[
 \frac{2\gamma_{18}}{(2T)^{18}}+3Te^{-T}
   +2e^{-T/2}\sum_j|v_j|(2/T)^j.
\]
Indeed on $[0,1]$ use $|T_n|\le1$ and the series remainder $2(u/2)^{18}$. On $[1,2]$ the radical factors integrate to $\pi\sqrt2$. For the extended polynomial on $[1,\infty)$ use $e^{-tu}\le e^{-T/2}e^{-tu/2}$.

For approximants with absolute coefficient norms $N,n$ at $T^{-1}$ and errors $E,e$, use product error $E(n+e)+Ne$. With product coefficients $w_j$ and final error $E_*$ the tail integral lies in
\[
 \frac{1}{14\pi^{3/2}}\left[\sum_j\frac{w_j}{(2j+1)T^j}\ \pm E_*\right].
\]
Here $\sqrt{2T}=14$. Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$, alternating remainders and integer square roots bound $\pi^{3/2}$. Round each $J_v$ outwards on a $10^{-17}$ grid. Choosing the upper endpoint of each \emph{signed product} after cubic collection gives $I\ge\sum c_vJ_v$.

\subsection{Positivity after deleting the core}
For shell configuration $\eta$, core spins $\xi$ and $j$ agreeing incident bonds put
\[
 W(\eta,\xi)=R^j S_0^{36-j},\qquad Z_\eta=\sum_\xi W(\eta,\xi).
\]
The conditional law is $W/Z_\eta$. If $P$ denotes the shell law and $\nu$ its law on core deletion, then $P$ is $\nu$ tilted by $Z_\eta$. This relation holds in finite free boxes and in the limit since reweighting by $1/Z_\eta$ is bounded and strictly positive.

Represent each surviving displacement in \eqref{bound} by the stored pair in $B$, taking the zero displacement as 1. Subtract $I[(r^2+1)/(r^2-1)-\sigma_0\sigma_{e_1}]$ from the resulting pair sum. Add the 91 weighted differences of congruent products in the witness, with weights in units of $10^{-12}$. The verifier checks that both masks in each difference have even cardinality and are congruent by a translation and a signed coordinate permutation. Their expectations cancel. Average over the 48 signed coordinate permutations to get $\bar O$. Since $C_*>0$, $\E\bar O\le\mathcal L$.

For either plane $x=0$ or $x=y$ fix the shell spins on the plane. With rows and columns indexed by the two reflected strict halves, the matrix of joint shell probabilities under $\nu$ for this assignment is positive semidefinite. In a symmetric free box, conditioning on the whole remaining plane makes the halves independent and identically distributed after reflection. There is no crossing bond. Hence the matrix is a mixture of outer products. The limit follows by the reweighting just proved.

The witness supplies 32 integer Gram matrices at scale $2^{20}$, including the fixed assignments and symmetry identifications. It checks symmetry. After positive rescaling, with pivot $p>0$, column $v$ and remaining block $B'$ of size $m$, the next matrix is
\[
 B'_{ij}-\lfloor v_i v_j/p\rfloor-m\mathbf{1}_{i=j}.
\]
The true Schur complement dominates it in positive semidefinite order because the symmetric matrix of fractional parts has norm at most $m$. Induction through positive pivots proves positivity.

Define $A(\eta)$ as the sum of the integer entries over blocks whose fixed plane spins match $\eta$, at the row and reflected column specified by its two halves. Positivity of the trace products gives $\sum_\eta\nu(\eta) A(\eta)\ge0$. Consequently
\begin{equation}\label{end}
 0\ge\mathcal L\ge \sum_\eta P(\eta)
 \left[\frac{\sum_\xi W(\eta,\xi)\bar O(\eta,\xi)}{Z_\eta}
 -\frac{S_0^{36}A(\eta)}{2^{20}Z_\eta}\right].
\end{equation}
The shell law is constant on orbits of signed coordinate permutations and global spin reversal. Even cardinality makes $\bar O$ invariant under global spin reversal as well. Transforming $\eta,\xi$ together preserves the agreement count, so $Z_\eta$ and the first conditional term are constant on each orbit. The verifier averages the brackets on all 3,236 orbits partitioning the $2^{18}$ assignments. It uses a seven-spin Walsh transform for the core and all images for the matrix term. The minimum orbit average, multiplied by $10^{12}$ and rounded down, is $183571$. This positive separation margin contradicts \eqref{end}. Thus $m(K)>0$ and $K_c\le K<q$, completing Theorem~\ref{main}. The margin measures separation of linear constraints and has no direct interpretation as magnetization.

\section{Reproducing the certificates}
Use the two linked files in separate directories. Each contains its numerical witnesses. Run \verb|python3 -I run.py| with assertions enabled in each directory, with Python 3.12 and NumPy (the platform specifies 2.2.6). Use the lower output from the first calculation and the upper output from the second. The other endpoints play no role here.

\paragraph{Lower.} The \href{https://github.com/huebner21/open-math-agents/blob/24fd9b65cc00e065907c9483eecefecc66010029/evidence/physics/cubic-lattice-ising-critical-point/huebner21-5/run.py}{reinforced verifier} in \pr{327468} gives the lower endpoint in Theorem~\ref{main}. It contracts only the 19 graphs with active tests. Its SHA-256 digest is
\begin{center}\small\ttfamily
32b2ae6c5dc4bfc6c460d88424672c111aa1a9960be0e4329fa79ffa953716f5
\end{center}
For a separate check on the even test, fix the central spin. The six remaining core sites are then conditionally independent given the shell. Multiply the six two-term sums, inserting the appropriate signs for marked spins, and add over both central signs. Evaluating the monomials directly in this way reproduces the ceiling $H_0$ rounded upward to $10^{-9}$.

\paragraph{Upper.} Use \verifier{} from \pr{302393}. Both its default and extended modes use the same upper certificate, which gives $22414723/100000000$. Its SHA-256 digest is
\begin{center}\small\ttfamily
80bc981349ff125fa083520ad4f072423865306626a828d44b5263252f926d33
\end{center}
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Diagnostic & Result\\
\midrule
Lower deficit $D$ and weight $M$ & $0,\ 12\,383\,483\,290$\\
Even tests and shell orbits & $556,\ 3\,236$\\
Upper polynomial leaves and maximum depths & $(524,21),\ (807,21)$\\
Positive matrices & 32\\
Upper shell orbits and scaled minimum floor & $3\,236,\ 183\,571$\\
\bottomrule
\end{tabular}
\end{center}
Two checks use different arithmetic for parts of the upper calculation. Fraction-free elimination on the decoded matrices gives positive leading principal minors in all 1,504 cases (27 matrices of size 32 and five of size 128). For the orbit represented by mask 27788, take the 18 shell sites in lexicographic order, the first at bit zero and a set bit meaning spin $-1$. There are 48 images including spin reversal. Direct summation of the $2^7$ core assignments by counting agreeing bonds, followed by averaging the Gram term, gives
\[
  \left\lfloor10^{21}\times\text{orbit mean in \eqref{end}}\right\rfloor
  =183571921291432.
\]
This check shares the local coefficients with the main calculation and bypasses its core transform.

Optimizers and sampled sign tests are unnecessary for replay. This is a computer-assisted proof with the arithmetic qualifications in Section~\ref{arith}. It has no proof-assistant certification.

\paragraph{Authorship and use of AI.}
K. H\"ubner directed the project. OpenAI Codex was used extensively to develop arguments, search for prior work, draft and revise the text, implement the verifiers and run internal checks. This manuscript is primarily AI-generated. Internal checks do not constitute independent peer review.

\end{document}